\pdftrailerid{}

\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[letterpaper,hmargin=1.06in,vmargin=1.01in]{geometry}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\newcommand{\plate}[3]{%
 \begin{figure}[!htbp]\centering
 \includegraphics[width=\linewidth]{figures/#1.pdf}
 \caption{\small #2}\label{#3}
 \end{figure}}
\newcommand{\papertitle}{Sharp range bounds and an Airy transmission edge in passive one-way chains}
\newcommand{\byline}{Mark Gladden - Astra 6.2}
\hypersetup{pdftitle={Sharp range bounds and an Airy transmission edge in passive one-way chains},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Ai}{Ai}
\DeclareMathOperator{\tr}{Tr}
\DeclareMathOperator{\Ran}{Ran}
\newcommand{\HH}{\mathcal H}
\newcommand{\SSS}{\mathfrak S}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\numberwithin{equation}{section}
\newcommand{\papabstract}{How many signals can traverse a dissipative chain whose drift eigenvalues all equal minus one? For homogeneous scalar one-way chains of range at most \(r\) with nonnegative damping at every frequency, we construct a local passive reservoir for which the number of modes above a fixed amplitude threshold grows as \(N^{1-1/(2r)}\) at times proportional to the length \(N\), before ballistic exit. We prove this exponent is sharp in the fixed-coefficient class and characterize its optimizers up to a phase rotation. For every optimizer of range at least two, the last modes have a common transmission spectrum on a time scale of order \(N^{1/3}\). After removal of the phase rotation and reversal of the output order, the finite propagators converge in Hilbert--Schmidt norm to an Airy Hankel operator. The limit gives a Fredholm determinant and locates the loss of positive unassisted quantum capacity in the vacuum realization. A matched admixture of first-difference loss gives a heat-deformed Airy operator at a specified calibration scale.}
\title{\papertitle}
\author{\byline\\{\small EQP.ai research laboratory}}
\date{}
\begin{document}
\maketitle
\begin{abstract}\papabstract\end{abstract}

\section{Transmission at a fixed time}
Consider a line of 2048 damped oscillators, initialized together and read out 512 time units later. Give each oscillator the same decay pole, choose the time unit so that pole is $-1$, and allow signals to move only to the right. With nearest-neighbor coupling, one particular passive line retains 26 orthogonal signal modes at or above half of their input amplitude. Adding a coupling to the next neighbor raises the count to 163, and allowing a third neighbor raises it to 305. There is no amplification in any of these three lines. What changes is the spatial difference to which the reservoir responds. A reservoir sensitive to an $r$th difference couples weakly to a wider band of smooth signals than one sensitive to a first difference (Figure~\ref{fig:band}). All three finite systems still have the same drift eigenvalues.

We study both the size of this surviving band and the disappearance of its last modes at the end of the line. Fix an integer $r\ge1$. Let $S_N$ be the right shift on $\C^N$ taking $e_j$ to $e_{j+1}$ for $1\le j<N$ and $e_N$ to zero. Our comparison class consists of polynomials $p$ with complex coefficients such that
\begin{equation}\label{eq:class}
 \deg p\le r,\qquad p(0)=-1,\qquad
 h(\theta):=-\operatorname{Re}p(e^{i\theta})\ge0 \quad(\theta\in\R).
\end{equation}
One polynomial is used for \emph{all} lengths. The drift $A_N=p(S_N)$ has diagonal $-1$ and no paths from right to left. Set $M_N(t)=\exp(tA_N)$ for $t\ge0$. For an amplitude threshold $0<\eta<1$, define
\[
 K_\eta(N,t)=\#\{j:\sigma_j(M_N(t))\ge\eta\}.
\]
By the singular-value min--max principle this is the greatest dimension of a subspace $V$ on which $\norm{M_N(t)x}\ge\eta\norm{x}$ for \emph{every} $x\in V$. This is a simultaneous mode count. It does not count input times remembered from a single ongoing scalar drive, and does not prescribe a local decoder.

Here is the family attaining the bound. Write $C_r=\binom{2r}{r}$ and
\begin{equation}\label{eq:stencil}
 p_r(z)=-1+\sum_{k=1}^r a_k z^k,\qquad
 a_k=\frac{2(-1)^{k+1}}{C_r}\binom{2r}{r+k},\qquad v_r=\frac{r}{2r-1}.
\end{equation}
The three lines above have polynomials $-1+z$, $-1+4z/3-z^2/3$, and $-1+3z/2-3z^2/5+z^3/10$, respectively. The missing lower powers in $-\operatorname{Re}p_r(e^{i\theta})$ concern the small \emph{frequency} $\theta$, not the range of the one-way couplings.

\begin{theorem}[Bulk, exit and rigidity]\label{th:bulk}
Fix $r\ge1$ and $0<\eta<1$. For $p_r$ and fixed $0<\alpha<1/v_r$,
\begin{equation}\label{eq:bulk}
 K_\eta(N,\alpha N)=\Theta_{r,\alpha,\eta}(N^{1-1/(2r)}).
\end{equation}
For fixed $\alpha>1/v_r$ one has $\norm{M_N(\alpha N)}\le C e^{-cN}$, with $C,c>0$ depending on $r,\alpha$. For every $p$ in \eqref{eq:class} and every fixed $\alpha>0$, the upper bound in \eqref{eq:bulk} holds with a constant allowed to depend on $p$. More precisely, if the largest zero order of $h$ is $2m$ the upper exponent is $1-1/(2m)$. When $h$ has no zeros the norm decays exponentially. If $K_\eta(N,\alpha N)\ge cN^{1-1/(2r)}$ for all sufficiently large $N$ and some fixed $c,\alpha>0$ and $0<\eta<1$, then $p(z)=p_r(e^{-i\theta_0}z)$ for some $\theta_0\in\R$. Such rotations have exactly the singular values of the propagator of $p_r$ at every length and time.
\end{theorem}

A different length scale describes the approach to exit. For $r\ge2$ put
\begin{equation}\label{eq:edgeunits}
 \beta_r=\frac{r^2}{6(2r-1)(2r-3)},\qquad
 \lambda(t)=(3\beta_r t)^{1/3},\qquad s_N=\frac{v_rt_N-N}{\lambda(t_N)} .
\end{equation}
Let $J_N$ reverse the coordinates and put $\HH=L^2(0,\infty)$. With indices $b=0,\ldots,N-1$, the isometry $E_N:\C^N\to\HH$ maps the $(b+1)$st unit vector to $\sqrt{\lambda}\,{\bf1}_{[b/\lambda,(b+1)/\lambda)}$, where $\lambda=\lambda(t_N)$.
\begin{theorem}[Critical transmission operator]\label{th:edge}
Fix $r\ge2$ and suppose $s_N\to s\in\R$, $t_N\to\infty$. For the canonical $p_r$,
\begin{equation}\label{eq:hs}
 Q_N=E_N J_N M_N(t_N)E_N^*\ \longrightarrow\ H_s
 \quad\text{in }\SSS_2(\HH),\qquad H_s(x,y)=\Ai(x+y+s).
\end{equation}
Here $\SSS_2$ carries the Hilbert--Schmidt norm. The singular values, padded with zeros, converge in $\ell^2$. Each positive threshold count stabilizes to the limiting count if the threshold is not a singular value of $H_s$. The products $Q_N^*Q_N$ converge in trace norm to $H_s^2$. For a phase rotation in Theorem~\ref{th:bulk}, the singular values and threshold counts are unchanged without a basis change. The two operator limits use the input and output bases that undo that rotation.
\end{theorem}

In particular the square has the usual Airy-kernel Fredholm determinant. For $r\ge2$ and all sufficiently large $N$, no signal retains half its amplitude at $t=N/v_r$, since $\norm{H_0}<1/2$. Theorem~\ref{th:vac} below locates a different crossing, at amplitude $1/\sqrt2$, where a vacuum channel loses its unassisted quantum capacity. These are distinct thresholds on the \emph{same} spectrum.

The proofs use two features of a one-way polynomial. Finite propagation is an exact compression of infinite-chain propagation, even when the Taylor series of the exponential extends beyond the right boundary. In the bulk, disjoint smooth inputs exploit this fact and a spatial weight controls leakage. At exit, output reversal turns the response into a corner Hankel matrix. A contour displaced from the unit circle by order $t^{-1/3}$ yields a tail bound for that entire corner. A pointwise cubic stationary-phase limit alone would give no control over the accumulated mass of its entries.

\section{The local reservoir and the meaning of a mode}
On the unit circle the binomial identity gives
\begin{equation}\label{eq:dark}
 h_r(\theta)=-\operatorname{Re}p_r(e^{i\theta})=
 \frac{\abs{1-e^{i\theta}}^{2r}}{C_r}.
\end{equation}
Indeed the constant coefficient of $(1-z)^r(1-z^{-1})^r$ is $C_r$ and the coefficient of $z^{\pm k}$ is $(-1)^k\binom{2r}{r+k}$. In particular $p_r(1)=0$. On the infinite line a signal of wave number $\theta$ has an amplitude factor $\exp[-t h_r(\theta)]$. The weakly attenuated band consequently has width of order $t^{-1/(2r)}$. Equation~\eqref{eq:dark} alone does not guarantee that those signals stay in a finite observation interval.

\plate{band-count}{Increasing the coupling range. \textbf{A:} infinite-line amplitude at $t=512$ from \eqref{eq:dark}; the dotted line marks half amplitude. \textbf{B:} finite-chain counts at $t=N/4$ on logarithmic axes. Circles, squares and triangles denote $r=1,2,3$, respectively. Lines connect counts; they are not fitted power laws.}{fig:band}

For the canonical real stencil, define an $N$ by $N+r$ matrix by
\[
 B_{j,j+a}=\sqrt{2/C_r}\,(-1)^a\binom ra \quad(0\le a\le r,\ 1\le j\le N),
\]
with other entries zero. Then, writing $A=p_r(S_N)$ and $K=BB^*$,
\begin{equation}\label{eq:noise}
 K=-(A+A^*)>0,\qquad
 \frac{\dd}{\dd t}\norm{e^{tA}x}^2=-\norm{B^*e^{tA}x}^2 .
\end{equation}
For the identity, fix rows $j,j+k$. The autocorrelation of the two stencils is $(2/C_r)(-1)^k\binom{2r}{r+k}$ by Vandermonde's convolution for $k\le r$, and zero for $k>r$. This gives diagonal $2$ and off-diagonal $-a_k$. The extra $r$ columns preserve this calculation even on the first and last rows. The first $N$ columns form a triangular matrix with nonzero diagonal, giving strict positivity. Each reservoir column touches at most $r+1$ consecutive sites. All $|a_k|\le2$ and all local coefficients are bounded independently of $N$ for fixed $r$.

\paragraph{Gaussian realization.}
For the real stencil, consider the Ornstein--Uhlenbeck process $\dd X=A X\dd t+B\dd W$ with independent standard Wiener processes for the columns of $B$. The stationary covariance solves the Lyapunov equation with solution $I$ by \eqref{eq:noise}. Stability follows from triangularity, so the stationary law is uniquely $\mathcal N(0,I)$. Indeed the integrated noise covariance at time $t$ is $I-M_N(t)M_N(t)^*$. An initial draw from $\mathcal N(x,I)$, independent of subsequent noise, therefore has law $\mathcal N(M_N(t)x,I)$ at readout. On a retained subspace, the least-squares inverse has noise covariance bounded by $\eta^{-2}I$ in orthonormal input coordinates. For $N\ge2$, this process is not reversible: the stationary current is $(A-A^*)x/2$ times its Gaussian density. The cancellation in \eqref{eq:noise} uses correlations induced by local reservoirs, not independent forcing at each site.

\paragraph{Bosonic realization.}
For annihilation operators $a=(a_1,\ldots,a_N)^T$, take a number-conserving Hamiltonian $a^\dagger H_1 a$ and loss operators $L_\ell$, with
\begin{equation}\label{eq:quant}
 H_1=\frac i2(A-A^*),\qquad L_\ell=\sum_j B_{j\ell}a_j,\qquad
 -iH_1-\tfrac12 K=A.
\end{equation}
Here $B$ is real. For a phase-rotated stencil replace $B$ by $DB$ and use $L_\ell=\sum_j\overline{(DB)_{j\ell}}a_j$, where $D$ is the site phase change in Section~\ref{sec:bulkproof}. With dissipator $L\rho L^\dagger-\{L^\dagger L,\rho\}/2$, these give the indicated first-moment drift, Hamiltonian range $r$, and no amplification. The vacuum is the stationary state: $K>0$ damps every finite-energy excitation, and the passive vacuum attenuator tends to replacement by vacuum as $M_N(t)\to0$. This last convergence extends from finite excitations by trace-norm approximation. The poles here are those of the one-particle drift, not a spectral-gap theorem for a generator on infinite-dimensional trace class.

With vacuum baths the channel has the linear input-output form $a_{\rm out}=M_N a_{\rm in}+R e_{\rm in}$, with $e_{\rm in}$ in vacuum and $RR^*=I-M_NM_N^*$. In singular coordinates for $M_N$, the environmental row vectors are orthogonal with lengths $\sqrt{1-\sigma_j^2}$. Normalizing the nonzero rows and completing to a passive mode basis gives independent pure-loss channels (a unit singular value needs no environmental input) of transmissivity $\tau_j=\sigma_j^2$. Thus an amplitude threshold $\eta$ corresponds to a power threshold $\eta^2$. With a thermal bath of mean occupation $\bar n$, the loss/gain pair $\sqrt{\bar n+1}L_\ell,\sqrt{\bar n}L_\ell^\dagger$ has the same drift. Its stationary state is the product thermal state with that mean occupation, since each bath has the same temperature and the Hamiltonian conserves total number. The transmission singular values remain meaningful but the vacuum-capacity conclusion does not carry over.

\section{Proof of the sharp bulk law}\label{sec:bulkproof}
Let $S$ be the bilateral shift on $\ell^2(\Z)$ and $P_N$ the projection to sites $1,\ldots,N$. Write
\[
 f_k(t)=[z^k]e^{t p(z)}\ (k\ge0),\qquad f_k(t)=0\ (k<0).
\]
The series is absolutely summable for every fixed $t$. Powers of the shift go only to the right; for each $k\ge0$, $P_NS^k|_{\Ran P_N}=S_N^k$. Hence
\begin{equation}\label{eq:compress}
 M_N(t)=P_N e^{t p(S)}|_{\Ran P_N},\qquad (M_N(t))_{ij}=f_{i-j}(t).
\end{equation}
The infinite evolution is the Fourier multiplier $e^{t p(e^{i\theta})}$. Compression of a contraction is a contraction. A spectral estimate for a fixed Toeplitz symbol cannot just be applied as $N$ grows, since here the symbol itself changes exponentially with $N$.

\subsection{The upper exponent and its equality case}
Each retained singular value contributes at least $\eta^2$ to the squared Frobenius norm, whence by Parseval
\begin{equation}\label{eq:frob}
 \eta^2 K_\eta \le \sum_{k=0}^{N-1}(N-k)|f_k(t)|^2
 \le \frac{N}{2\pi}\int_{-\pi}^{\pi}e^{-2t h(\theta)}\dd\theta .
\end{equation}
The trigonometric polynomial $h$ is nonnegative with mean one, so is not identically zero. Multiplying its Laurent polynomial by $z^r$ yields an ordinary polynomial of degree at most $2r$. Thus each of its finitely many circle zeros has even order $2m_j\le2r$. Near such a zero $\theta_j$, $h\ge c_j|\theta-\theta_j|^{2m_j}$. Integration on those neighborhoods gives $O(t^{-1/(2m_j)})$ per zero, and the complement contributes exponentially little. Taking $t=\alpha N$ in \eqref{eq:frob} proves the claimed upper exponent. If there are no zeros, the Fourier multiplier itself has norm $e^{-t\min h}$.

Attainment of the lower power forces a zero of order $2r$ at some angle $\theta_0$. Write $z_0=e^{i\theta_0}$ and let $H$ be the Laurent polynomial with $H(e^{i\theta})=h(\theta)$. Both $z^r H(z)$ and $(1-\bar z_0 z)^r(z-z_0)^r$ have degree at most $2r$ and a root of multiplicity $2r$ at $z_0$, so are proportional. On the circle this gives $h(\theta)$ proportional to $|1-\bar z_0 e^{i\theta}|^{2r}$; the average fixes the factor at $1/C_r$. The real part determines every positive-frequency coefficient of $p$, and $p(0)=-1$ fixes its imaginary constant. Thus $p(z)=p_r(e^{-i\theta_0}z)$. For $D_{jj}=e^{-i(j-1)\theta_0}$ one has $D S_N D^*=e^{-i\theta_0}S_N$ and hence $M_N^{(\theta_0)}=D M_N D^*$. This proves the exact, finite-size spectral assertion. It also prevents cancelling the cubic dispersion below while keeping maximal darkness in this class.

\subsection{Disjoint, compactly supported inputs}
On the infinite line let $\Delta=I-S$. Pick an integer $q>r$ and define a bump $b_j=u(j/q)$ with $u(x)=\sin^r(\pi x)$ on $[0,1]$ and $u=0$ off that interval. The first $r-1$ derivatives and $u$ itself vanish at both endpoints (for $r=1$ only $u$ is required). Thus $u\in H^r(\R)$ and repeated use of the fundamental theorem of calculus gives
\[
 |\Delta^r b_j|^2\le q^{-2r}\int_{[0,1]^r}
 \left|u^{(r)}\big((j-u_1-\cdots-u_r)/q\big)\right|^2
 \dd u_1\cdots\dd u_r .
\]
Summing over $j$ and integrating first in $u_1$ tiles the real line and gives the bound $q^{1-2r}\|u^{(r)}\|_2^2$. On the unit interval $\sin^r(\pi x)$ has frequencies $\pi(r-2k)$, differing by multiples of $2\pi$ and of magnitude at most $r\pi$. Orthogonality gives $\|u^{(r)}\|_2^2\le(r\pi)^{2r}\|u\|_2^2$. Exact trapezoidal integration of $\sin^{2r}(\pi x)$ for $q>r$ gives $\norm{b}^2=q\|u\|_2^2=qC_r/4^r$. Therefore
\begin{equation}\label{eq:bump}
 \norm{\Delta^r b}^2\le (r\pi/q)^{2r}\norm{b}^2 .
\end{equation}
Translate copies of $b$ at spacing $q+r$. Their supports are disjoint even \emph{after} taking $r$ differences. Thus \eqref{eq:bump} holds for every linear combination $x$ of the copies. Write $T(t)=e^{t p_r(S)}$. In the infinite-chain Fourier integral for $\norm{T(t)x}^2$, apply $e^{-u}\ge1-u$ and \eqref{eq:dark} to get
\begin{equation}\label{eq:intr}
 \norm{T(t)x}^2\ge\norm{x}^2-\frac{2t}{C_r}\norm{\Delta^r x}^2.
\end{equation}
For $\delta=(1-\eta^2)/2$ choose
\begin{equation}\label{eq:q}
 q=\max\left\{r+1,\left\lceil r\pi
 \left(\frac{2t}{C_r\delta}\right)^{1/(2r)}\right\rceil\right\}.
\end{equation}
The intrinsic loss of squared norm in \eqref{eq:intr} is then at most $\delta\norm{x}^2$. It remains to keep the output in the observation interval.

\subsection{Boundary loss on both sides of exit}
Put $g(\mu)=\max_\theta\operatorname{Re}p_r(e^{\mu+i\theta})$. By \eqref{eq:dark} there is a unique maximizing angle at $\mu=0$. As $\mu\to0$, any maximizing angles tend to zero modulo $2\pi$. Evaluating the maximum at zero for a lower bound and using the radial Taylor expansion at a maximizing angle for an upper bound gives $g(\mu)=v_r\mu+o(|\mu|)$ from both sides. Here $p_r'(1)=v_r$, as follows from the binomial sums in Section~\ref{sec:contour} (also directly for $r=1$).

For $\mu>0$ conjugating with the weight $e^{\mu j}$ replaces $S$ by $e^\mu S$. Fourier transformation gives a weighted norm at most $e^{tg(\mu)}$. Applied to data supported in $1,\ldots,L$, this yields
\begin{equation}\label{eq:leak}
 \norm{{\bf1}_{j>N}T(t)x}\le e^{-\mu(N+1-L)+t g(\mu)}\norm{x}.
\end{equation}
One may first apply the weight to a finitely supported input: the entire series for the multiplier converges on the weighted circle, so no boundedness of the unbounded position weight on unweighted $\ell^2$ is being assumed. For $\alpha v_r<1$ choose $0<\ell<1-\alpha v_r$ and let $L=\lfloor\ell N\rfloor$. A small fixed $\mu>0$ makes $\alpha g(\mu)<\mu(1-\ell)$, so \eqref{eq:leak} is exponentially small at $t=\alpha N$. There is no loss at the left boundary. Combining with \eqref{eq:intr} gives $\norm{M_N(t)x}^2\ge(1-2\delta)\norm{x}^2$ for all large $N$ on the span of $\lfloor L/(q+r)\rfloor$ bumps. Equation~\eqref{eq:q} and min--max give the matching lower bound.

For the opposite inequality conjugate on the finite chain by the decreasing weight $e^{-\mu j}$, of condition number $e^{\mu(N-1)}$. The Hermitian part of $p_r(e^{-\mu} S_N)$ is the compression of its bilateral counterpart, so is bounded above by $g(-\mu) I$. Applying the energy inequality to its exponential gives
\[
 \norm{M_N(t)}\le e^{\mu(N-1)+t g(-\mu)} .
\]
When $\alpha v_r>1$, $\mu+\alpha g(-\mu)<0$ for a small positive $\mu$. This proves the post-exit estimate and completes Theorem~\ref{th:bulk}. Both weight arguments need a strict margin. The equality case concerns a different operator limit.

\section{A coefficient estimate at the dispersive front}\label{sec:contour}
We now work with the real representative $p_r$ and write $v=v_r$ and $\beta=\beta_r$. For $r\ge2$, the angular damping is at least quartic at zero whereas the phase already has a cubic term. At wave numbers of order $t^{-1/3}$ this gives an order-one phase correction and vanishing intrinsic damping. In particular the power $1/(2r)$ that describes the bulk band does not give the width in time of the last transmission modes.

\begin{lemma}[Stencil moments]\label{lem:mom}
For $r\ge2$, $F(w)=p_r(e^w)$ satisfies
\begin{equation}\label{eq:mom}
 F(w)=v w-\beta w^3+O(w^4),\qquad
 \sum_{k=1}^r k^3a_k=-\frac{r^2}{(2r-1)(2r-3)} .
\end{equation}
\end{lemma}
\begin{proof}
The real part in \eqref{eq:dark} and reality of the coefficients give $F(0)=F''(0)=0$. For the odd derivatives one can use the falling factorial $n^{\underline j}=n(n-1)\cdots(n-j+1)$ with $n^{\underline 0}=1$. Write $n=r+k$ and
\[
 T_j=\sum_{n=r+1}^{2r}(-1)^{n-r}n^{\underline j}\binom{2r}{n}
 =-(2r)^{\underline j}\binom{2r-j-1}{r-j},\quad j=0,1,2,3 .
\]
The identity follows by moving the falling factorial onto $2r$, then summing the alternating tail with Pascal's recurrence. The binomial is zero for negative lower index, including $r=2,j=3$, where the remaining alternating sum is complete. For the linear moment $-2(T_1-rT_0)/C_r=r/(2r-1)$; $r=1$ follows directly from $p_1$. For the cubic, expand
\[
 (n-r)^3=n^{\underline3}+(3-3r)n^{\underline2}
 +(1-3r+3r^2)n-r^3 .
\]
Multiplying the corresponding combination of $T_3,T_2,T_1,T_0$ by $-2/C_r$ gives \eqref{eq:mom}. For example $r=2$ gives $\beta=2/9$. For $r\ge3$ even the quartic term vanishes by \eqref{eq:dark}.
\end{proof}

\begin{lemma}[Inward contour]\label{lem:coeff}
Fix $r\ge2$. For each $a>0$ there is $C_a$ such that, for all sufficiently large $t$, all $k\ge0$, and $\lambda=(3\beta t)^{1/3}$,
\begin{equation}\label{eq:coeff}
 |f_k(t)|\le C_a\lambda^{-1}\exp[-a(vt-k)/\lambda].
\end{equation}
If $d_t=(vt-k)/\lambda\to d\in\R$, then $\lambda f_k(t)\to\Ai(d)$, locally uniformly in the scaled coordinate.
\end{lemma}
\begin{proof}
Fix a small arc $|\theta|\le\delta_0$ around zero. Reality of the Taylor coefficients and \eqref{eq:mom} give
\[
 \operatorname{Re}F'(i\theta)=v+3\beta\theta^2+O(\theta^4),\qquad
 \operatorname{Re}F''(i\theta)=O(\theta^2).
\]
Since $\beta>0$, a radial step of size $-\mu$, $0<\mu<\mu_0$, gives on that arc
\begin{equation}\label{eq:radial}
 \operatorname{Re}F(-\mu+i\theta)
 \le -v\mu+C\mu^3-c\mu\theta^2-c\theta^{2r}.
\end{equation}
Indeed $\operatorname{Re}F(i\theta)=-h_r(\theta)\le-c'\theta^{2r}$, and the linear radial term has quadratic angular coefficient $-3\beta\mu$. After decreasing $\delta_0$ and $\mu_0$, the errors $O(\mu\theta^4+\mu^2\theta^2)$ absorb into this strictly negative term. The remaining radial Taylor remainder is uniform $O(\mu^3)$. Away from the arc $\operatorname{Re}F(-\mu+i\theta)\le-c_0$ by compactness since the original circle has only one zero of $h_r$.

Extract the coefficient on $|z|=e^{-\mu}$:
\[
 f_k(t)=\frac1{2\pi}\int_{-\pi}^\pi
 \exp\{tF(-\mu+i\theta)-k(-\mu+i\theta)\}\dd\theta .
\]
Set $\mu=a/\lambda$. In \eqref{eq:radial} the cost $t\mu^3$ remains bounded, while the angular integral of $\exp(-ct\mu\theta^2)$ is $O(\lambda^{-1})$. The outside arc costs at most a constant multiple of $\exp(-c_0t+k\mu)$, absorbed by the right side of \eqref{eq:coeff} since $v\mu t=o(t)$. The estimate holds even for $k$ far into the oscillatory side, where it need not be useful.

Now take $\theta=u/\lambda$ and write $w=-a+iu$. The exponent on compact $u$-intervals becomes
\[
 tF(w/\lambda)-kw/\lambda=d_t w-w^3/3+O(t|w|^4/\lambda^4).
\]
The last term tends to zero. For $d_t$ in a compact set \eqref{eq:radial} gives an integrable bound $C e^{-c_a u^2}$ on the dilated small arc, and the outside arc contributes $o(1)$ even after multiplying by $\lambda$. Thus
\begin{equation}\label{eq:airy}
 \lim\lambda f_k(t)=\frac1{2\pi}\int_\R
 e^{d(-a+iu)-(-a+iu)^3/3}\dd u=\Ai(d).
\end{equation}
The last integral is the shifted Airy contour, obtained from the usual cubic Fourier representation by displacement to this absolutely convergent line. Bounds are uniform on compact $d$-sets, proving the sequential and local uniform claims.
\end{proof}

\section{From the finite corner to the whole spectrum}
With both coordinates numbered $0,\ldots,N-1$ after output reversal, \eqref{eq:compress} gives an \emph{exact} Hankel matrix
\begin{equation}\label{eq:corner}
 (J_N M_N)_{a+1,b+1}=f_{N-1-a-b}(t_N),\qquad f_k=0\quad(k<0).
\end{equation}
It is the distance \emph{from the last output site} that must be paired with the distance from the first input site. The triangular cutoff $a+b\le N-1$ is part of the finite matrix and no reflecting boundary condition is imposed. Figure~\ref{fig:corner} illustrates the change of coordinates.

\plate{index-corner}{Exact index pattern for $N=4$, with the time argument suppressed. \textbf{A:} entries of the propagator in physical order. \textbf{B:} reversing the outputs turns occupied diagonals into anti-diagonals and moves $f_3$ to the upper left. Shading labels indices, not magnitudes or signs.}{fig:corner}

\begin{proof}[Proof of Theorem~\ref{th:edge}]
With $\lambda=\lambda(t_N)$ we have $t_N\sim N/v$, $N/\lambda\to\infty$. The kernel of $Q_N$ is $\lambda f_{N-1-a-b}$ on mesh rectangles $(a,b)$ retained in \eqref{eq:corner}, and zero elsewhere. This factor of $\lambda$ accounts for both normalized step functions in $E_N$. For fixed $x,y\ge0$, eventually $a=\lfloor\lambda x\rfloor$ and $b=\lfloor\lambda y\rfloor$ belong to the triangle, and their scaled coefficient coordinate equals
\[
 d_N=s_N+(1+a+b)/\lambda\longrightarrow s+x+y .
\]
Lemma~\ref{lem:coeff} gives pointwise convergence. At all $x,y\ge0$, including the discarded portion, the same lemma with any fixed positive contour displacement $a_0$ bounds the kernel by $C e^{-a_0(x+y)}$, uniformly along the sequence. Here $s_N$ is bounded and rounding the mesh shifts $d_N$ by at most $1/\lambda$ relative to $s_N+x+y$. This envelope is square integrable on the quadrant. Dominated convergence proves \eqref{eq:hs}.

For Hilbert--Schmidt operators the $\ell^2$ distance of singular-value lists is at most their Hilbert--Schmidt distance (the finite-dimensional singular-value perturbation inequality extends by finite-rank approximation). In particular the largest singular value converges and a gap around any fixed positive non-spectral threshold yields eventual equality of the counts. All nonzero singular values of $Q_N$ are those of $M_N$, as $E_N$ is isometric and $J_N$ unitary. Finally,
\[
 \|Q_N^*Q_N-H_s^2\|_{\SSS_1}
 \le(\|Q_N\|_{\SSS_2}+\|H_s\|_{\SSS_2})\|Q_N-H_s\|_{\SSS_2}.
\]
We used that the real symmetric limiting kernel defines a self-adjoint operator. For the rotated propagator the operator on the left of \eqref{eq:hs} is $E_N J_N (D^*M_N^{(\theta_0)}D)E_N^*$. This is exactly $Q_N$. In the original site bases the singular values agree, but neither the rotated kernel nor its Gram operator is asserted to have the displayed operator limit.
\end{proof}

\begin{corollary}[Determinants and nominal exit]\label{cor:tw}
Let $K_{\Ai}$ on $L^2([s,\infty))$ have kernel
\[
 K_{\Ai}(X,Y)=\int_0^\infty \Ai(X+u)\Ai(Y+u)\dd u .
\]
In the regime of Theorem~\ref{th:edge}, for each $z\in\C$,
\[
 \det(I-zM_N(t_N)^*M_N(t_N))\longrightarrow\det(I-zK_{\Ai}).
\]
At $z=1$ the right side is $F_2(s)$, the GUE Tracy--Widom determinant. At $s=0$ one has $\norm{H_0}\le (6\pi\sqrt3)^{-1/2}<1/2$.
\end{corollary}
\begin{proof}
Multiplication of kernels identifies $H_s^2$ with $K_{\Ai}$ under translation $X=x+s$. Trace-norm continuity of the Fredholm determinant gives the formula; the Airy determinant and Hankel-square identifications are classical \cite{TW,Blower}. The formula here concerns a deterministic transmission matrix, not a law of a random exit time.

For the bound, $\tr H_0^2=\int_0^\infty x\Ai(x)^2\dd x=:I$. Let $J=\int_0^\infty\Ai'(x)^2\dd x$. The Airy equation gives $I=-\Ai(0)\Ai'(0)-J$ by integration by parts. Integrating $(x\Ai'(x)^2)'$ and then $x^2(\Ai(x)^2)'$ gives $J=2I$, since the boundary terms vanish. From the Airy values $\Ai(0)=1/(3^{2/3}\Gamma(2/3))$, $\Ai'(0)=-1/(3^{1/3}\Gamma(1/3))$ and the gamma reflection formula we obtain $I=1/(6\pi\sqrt3)$. The operator norm is at most the Hilbert--Schmidt norm.
\end{proof}

\section{A specified residual loss and its calibration scale}
An imperfect cancellation of quadratic dissipation can affect the bulk band and the critical edge at different scales. The following result treats a passive mixture of two specified reservoirs. It makes no assertion about general perturbations of the coherent couplings or noise.

\begin{theorem}[Matched first-difference admixture]\label{th:heat}
Fix $r\ge2$, let $\epsilon=\epsilon_N\in[0,1]$, and set
\[
 p_\epsilon=(1-\epsilon)p_r+\epsilon p_1,\quad
 v_\epsilon=(1-\epsilon)v_r+\epsilon,\quad
 \beta_\epsilon=(1-\epsilon)\beta_r-\epsilon/6 .
\]
Suppose $\epsilon_N\to0$, $\beta_\epsilon>0$, $t_N\to\infty$ and, with $\lambda=(3\beta_\epsilon t_N)^{1/3}$,
\[
 \frac{v_\epsilon t_N-N}{\lambda}\to s\in\R,\qquad
 \rho_N=\frac{\epsilon t_N}{2\lambda^2}\to\rho\in[0,\infty).
\]
Use this $\lambda$ for $E_N$. For $M_N(t_N)=\exp[t_Np_\epsilon(S_N)]$ the embedded, reversed propagators converge in $\SSS_2$ to the Hankel operator $H_{s,\rho}$ with kernel $G_\rho(x+y+s)$, where
\begin{equation}\label{eq:heat}
 G_\rho(d)=\exp(\rho d+2\rho^3/3)\Ai(d+\rho^2).
\end{equation}
\end{theorem}
\begin{proof}
There is a passive realization at each $N$: concatenate $\sqrt{1-\epsilon}B_r$ and $\sqrt\epsilon B_1$ horizontally and mix the corresponding Hamiltonian matrices linearly. The squared noise factor is the required convex combination \eqref{eq:noise}, with scalar diagonal drift still $-1$.

Set $F_\epsilon(w)=p_\epsilon(e^w)$. The expansion holds uniformly for small $\epsilon$:
\[
 F_\epsilon(w)=v_\epsilon w+(\epsilon/2)w^2-\beta_\epsilon w^3+O(w^4).
\]
On the inward contour of Lemma~\ref{lem:coeff}, the $r$-part contributes its bound \eqref{eq:radial}. For the first-difference part,
\[
 \operatorname{Re}F_1(-\mu+i\theta)
 =-1+e^{-\mu}\cos\theta
 \le-\mu+C\mu^2-c\theta^2
\]
on a fixed small arc. Together these bounds give there
\[
 \operatorname{Re}F_\epsilon(-\mu+i\theta)
 \le-v_\epsilon\mu+C(\mu^3+\epsilon\mu^2)
 -c(\mu\theta^2+\theta^{2r}+\epsilon\theta^2),
\]
uniformly for small $\epsilon,\mu$. The outside arc again has uniform strictly negative real part. With $\mu=a/\lambda$, both $t_N\mu^3$ and $t_N\epsilon\mu^2$ stay bounded. Thus the integrable Gaussian bound on rescaled $u$ and the exponential envelope on the corner remain valid.

For $d=(v_\epsilon t_N-k)/\lambda$ tending to a fixed value, the scaled coefficient has limiting contour exponent $dw+\rho w^2-w^3/3$ on $w=-a+iu$. With $w=z+\rho$ the exponent becomes $-z^3/3+(d+\rho^2)z+\rho d+2\rho^3/3$. Since the new contour has negative real part $-a-\rho$, \eqref{eq:airy} gives \eqref{eq:heat}. The same step-function embedding and square-integrable exponential envelope as in \eqref{eq:corner} prove convergence in Hilbert--Schmidt norm.
\end{proof}

Since $t_N\sim N/v_r$ in the theorem, a nonzero finite $\rho$ corresponds to $\epsilon_N$ of order $N^{-1/3}$. For $\epsilon_N=o(N^{-1/3})$ the ordinary Airy kernel returns, \emph{after} centering at $v_{\epsilon_N}t_N$. Using $v_r$ instead can displace the front by order $\epsilon_N N$, much larger than $\lambda$. For $\rho>0$ the determinant of the deformed square is not identified with $F_2$.

Compare with the damping cost at the bulk frequency $|\theta|\asymp t^{-1/(2r)}$. There the additional quadratic term costs order $\epsilon t^{1-1/r}$ in the exponent, requiring $\epsilon=O(t^{-(r-1)/r})$ for bounded cost. For any fixed $\epsilon>0$ the zero of the mixed damping is quadratic, not of order $2r$. Observing an Airy-scale last-mode edge does not certify retention of the optimal bulk band. The $N$-dependent family in Theorem~\ref{th:heat} is deliberately outside the fixed-polynomial comparison in Theorem~\ref{th:bulk}.

\section{A vacuum quantum-capacity cutoff}
Use the vacuum realization \eqref{eq:quant}. The channel is the map from all initial sites to all readout sites at a given storage time. Write $\mathcal Q_N(t)$ for its unassisted quantum capacity per independent use of this $N$-mode channel. Encoding and decoding are unrestricted, including passive mode changes and coding across channel uses. We use the energy-unconstrained capacity.

\begin{theorem}\label{th:vac}
For every finite $N$ and $t\ge0$, the vacuum channel has
\begin{equation}\label{eq:qzero}
 \mathcal Q_N(t)=0\quad\Longleftrightarrow\quad \norm{M_N(t)}\le1/\sqrt2.
\end{equation}
For the canonical chains of fixed $r\ge2$ (and their phase rotations), let $T_Q(N)$ be the unique time of equality in this norm criterion. There is a unique real $s_Q$ satisfying $\norm{H_{s_Q}}=1/\sqrt2$, and
\begin{equation}\label{eq:quanttime}
 T_Q(N)=\frac N{v_r}+\frac{s_Q}{v_r}
 \left(\frac{3\beta_r N}{v_r}\right)^{1/3}+o(N^{1/3}).
\end{equation}
In particular $s_Q<0$. Quadrature gives $s_Q\simeq-1.8223431036$.
\end{theorem}
\begin{proof}
The singular-coordinate decomposition yields a tensor product of pure-loss channels with $\tau_j=\sigma_j(M_N)^2$. If every $\tau_j\le1/2$, the environmental output of each factor can be further attenuated to simulate its receiver output. The simulating pure-loss factor has transmissivity $\tau_j/(1-\tau_j)$, up to a phase. Simulating all receiver outputs this way makes the joint channel antidegradable, hence of zero unassisted capacity \cite{Caruso,Wolf}. Conversely, any one factor with $\tau>1/2$ has positive capacity. For example at any mean occupation $E>0$ the thermal-input coherent information $g(\tau E)-g((1-\tau)E)$ is positive, with $g(x)=(x+1)\log_2(x+1)-x\log_2 x$. Sending on that factor alone suffices. No additivity assertion about a product with both kinds of factors is needed. For the finite drift, $K>0$ in \eqref{eq:noise} gives $\norm{e^{uA}}\le e^{-u\lambda_{\min}(K)/2}<1$ for $u>0$. By the semigroup property the largest singular value decreases strictly and continuously from one to zero. There is exactly one crossing.

We record why the limiting crossing is unique. Translation and rapid positive-argument Airy decay give continuity in Hilbert--Schmidt norm in $s$, by dominated convergence on compact $s$-intervals. Write $P_s={\bf1}_{[s,\infty)}$ on $L^2(\R)$ and $\mathcal A$ for the whole-line Airy transform with kernel $\Ai(x+y)$. Fourier transformation writes $\mathcal A$ as reflection composed with multiplication by a unimodular cubic phase, hence as a unitary involution. The kernel $K_{\Ai}$ on the whole line represents the nonzero projection $\Pi=\mathcal A P_0\mathcal A$. Thus $\norm{H_s}^2=\norm{P_s\Pi P_s}$. Exhausting the line as $s\to-\infty$ gives strong convergence to $\Pi$, so the limiting norm is one. As $s\to+\infty$ the Hilbert--Schmidt norm of $H_s$ tends to zero by Airy decay.

Compression makes this norm nonincreasing. For strictness take $s_1<s_2$ and suppose the positive norms agree. A unit maximizing eigenvector on $[s_2,\infty)$ exists by compactness and positivity, and its zero extension attains the same maximum on $[s_1,\infty)$. It is therefore an eigenfunction there as well. On the larger interval the integral operator with kernel $K_{\Ai}$ sends that function to a real analytic function of $X$: on each compact complex neighborhood of real $X$, the Airy factor $\Ai(X+u)$ and its derivatives have exponential decay as $u\to\infty$, and the other factor integrated against an $L^2$ function is bounded by its $L^2$ norm times the corresponding Airy tail norm. The analytic image vanishes on $(s_1,s_2)$, thus vanishes identically, which contradicts a positive eigenvalue. Positivity of the top eigenvalue at every finite $s$ follows, for instance, from $\tr H_s^2=\int_0^\infty u\Ai(u+s)^2\dd u>0$.

It follows that $\norm{H_s}=1/\sqrt2$ has exactly one solution, negative by Corollary~\ref{cor:tw}. For fixed $s$, choose times with scaled coordinate tending to $s$, for example $t=N/v_r+(s/v_r)(3\beta_rN/v_r)^{1/3}$. Theorem~\ref{th:edge} gives convergence of the norm at those times. Taking $s=s_Q\pm\delta$, strict monotonicity puts the finite crossing between them for all sufficiently large $N$. Letting $\delta\downarrow0$ proves \eqref{eq:quanttime}.
\end{proof}
The cutoff concerns repeated uses with independent vacuum environments. It does not rule out two-way-assisted communication below transmissivity $1/2$, and a positive unassisted asymptotic rate does not promise a reliable one-shot stored qubit.

\section{Finite chains and limiting values}
The following finite-size calculations illustrate the estimates. They use the original coefficients without fitting. To obtain the lower-triangular response, sample $\exp[t p_r(e^{i\theta})]$ on an oversampled equispaced grid and take Fourier coefficients by FFT. This avoids cancellation between large alternating Taylor terms. Direct matrix exponentiation at small size checks this computation. For small late-time norms we use direct exponentiation rather than comparing with an FFT noise floor.

\begin{table}[!htbp]\centering
\caption{\small Number of modes retaining at least half amplitude at $t=N/4$.}\label{tab:counts}\smallskip
\begin{tabular}{@{}r@{\hspace{1.7em}}r@{\hspace{1.7em}}r@{\hspace{1.7em}}r@{}}
\toprule
$N$ &$r=1$&$r=2$&$r=3$\\\midrule
128&7&20&30\\
256&9&34&54\\
512&13&58&96\\
1024&18&97&171\\
2048&26&163&305\\\bottomrule
\end{tabular}
\end{table}

For $r=2$, $N=2048$ and $t=512$, equation~\eqref{eq:q} gives $q=30$. Taking $\ell=(1-\alpha v_r)/2$ yields $L=853$ and 26 disjoint inputs. The smallest singular value on their span is $0.9569701881$, compared with the optimized count of 163 in Table~\ref{tab:counts}. For the late-time comparison $t=1.3N/v_r$, the $r=2$ norms at $N=32,64,128$ are $1.226\times10^{-3}$, $1.955\times10^{-5}$ and $6.612\times10^{-9}$. These are neither certificates of an asymptotic rate nor measurements of a physical device.

The finite edge calculations use an $L\times L$ corner of \eqref{eq:corner}. There are $m=N-k$ copies of $f_k$ in the full matrix, of which $c_L(m)=\max(0,\min(m,2L-m))$ lie in the corner. The squared Frobenius error after zero-padding is therefore
\[
  \sum_{k=0}^{N-1}\big[N-k-c_L(N-k)\big]|f_k|^2.
\]
Its square root bounds the absolute error in each singular value. The main finite-chain sweep monitored the difference of full and corner squared norms, clipped at zero; cancellation makes tiny values of that diagnostic unreliable. An independent check at the nine cutoff estimates below instead sums the nonnegative omitted terms directly.

\plate{edge-cutoff}{\textbf{A:} largest singular value of $H_{s,\rho}$ by quadrature ($H_{s,0}=H_s$). \textbf{B:} unperturbed corner crossings at time $t$, plotted as $(v_rt-N)/\lambda(t)$, with logarithmically spaced chain lengths. The dotted line marks the continuum root $s_Q$. Within each group the markers are displaced horizontally for legibility; only their heights encode the computed values.}{fig:cut}

For Table~\ref{tab:airy} and Figure~\ref{fig:cut}A we use Gauss--Legendre nodes $x_i$ and weights $w_i$ on $[0,\max(18,16-s)]$. The entries are $\sqrt{w_iw_j}\,G_\rho(x_i+x_j+s)$, with $G_0=\Ai$.

\begin{table}[!htbp]\centering
\caption{\small Continuum Airy singular values, half-amplitude counts and determinants ($\rho=0$).}\label{tab:airy}\smallskip
\begin{tabular}{r rrr r}
\toprule
$s$ & $\sigma_1(H_s)$ & $\sigma_2(H_s)$ & $K_{1/2}(H_s)$ & $\det(I-H_s^2)$\\\midrule
$-4$ & 0.994595 & 0.805778 & 2 & 0.00354455\\
$-2$ & 0.759312 & 0.154751 & 1 & 0.41322414\\
$0$  & 0.174806 & 0.008499 & 0 & 0.96937283\\
$2$  & 0.010602 & 0.000207 & 0 & 0.99988755\\\bottomrule
\end{tabular}
\end{table}

The leading three singular values at $s=0$ are approximately $0.1748056425$, $0.0084987746$ and $0.0003754981$. At $N=8192$ the leading finite values are $0.1774669968$, $0.1749382188$ and $0.1748061948$ for $r=2,3,4$. Members with the same limiting edge need not have comparable finite-size corrections. For the structured perturbation at $s=0$, $\norm{H_{0,\rho}}$ is approximately $0.22632715$ at $\rho=1/2$ and $0.26687109$ at $\rho=2$. Comparing orders 240 and 360 tests quadrature at a fixed endpoint, not domain truncation; these values are not interval enclosures.

For the finite corner, let $\hat t$ be the computed time at which its norm crosses $1/\sqrt2$. We use $s_N(\hat t)=(v_r\hat t-N)/\lambda(\hat t)$, not the fixed-$N$ scale in \eqref{eq:quanttime}. At $N=8192$ these coordinates are $-1.817017$, $-1.824542$ and $-1.823599$ for $r=2,3,4$, respectively (Figure~\ref{fig:cut}). At the nine displayed corner crossings an inward-contour FFT gives omitted Frobenius norm below $3\times10^{-18}$ and $|\|Q_{\rm corner}\|-1/\sqrt2|<5\times10^{-13}$, both in floating point. These are checks on amplitudes, not rigorous error bars for crossing times. Quadrature of $H_s$ on $[0,20]$ changes the continuum root by less than $2\times10^{-12}$ between orders 280 and 420. An independent 160-node computation on $[0,24]$ agrees within $2\times10^{-13}$. The operator equation, not the decimal, defines $s_Q$.

\section{Comparison and limitations}
Feedforward chains with fast local dynamics and long memory occur in the work of Ganguli, Huh and Sompolinsky and of Goldman \cite{Ganguli,Goldman}. Baggio and coauthors study multidimensional communication in nonnormal systems \cite{Baggio}, and Haga and coauthors exhibit slow relaxation without closure of a Liouvillian gap \cite{Haga}. Our observable is a fixed-time subspace bound in a contractive network with locally correlated noise. None of the present arguments equates it with a scalar Fisher-memory curve or attributes it to transient norm amplification. Matching coherent and dissipative couplings to obtain directionality is established in reservoir engineering \cite{Metelmann}. High-order dissipative stencils are familiar in numerical analysis \cite{Mattsson}. Here the exact noise factorization keeps the physical noise level and deterministic propagation in the same model.

There is a specific obstruction to applying fixed-symbol Toeplitz distributions \cite{Parter}. Mele and coauthors use a Toeplitz singular-mode decomposition for a bosonic transmission line with memory \cite{Mele}. Their Theorem 7, equation (54) in the cited preprint version, bounds errors for Lipschitz test functions. The bound contains a term proportional to $\|b^{(k)}\|_2 N^{-k/(k+3/2)}$ for the $k$th angular derivative of a symbol $b$, $k\ge1$ fixed. In our case $b_N(\theta)=\exp[\alpha N p_r(e^{i\theta})]$. Its modulus is appreciable in a window of width $N^{-1/(2r)}$. There the phase derivative per unit time approaches $v_r\ne0$, so the leading differentiated term has magnitude comparable to $N^k|b_N|$ and all other terms are $O(N^{k-1}|b_N|)$. Integration gives $\|b_N^{(k)}\|_2\gtrsim N^{k-1/(4r)}$, with matching upper bound by the integral estimate in \eqref{eq:frob}. The derivative term in that bound does not vanish here. Removing the ballistic phase by a shift of order $N$ would move the finite boundary at leading order.

Randles and Saloff-Coste obtain Airy local limits for convolution powers \cite{Randles}, and Coulombel proves uniform front estimates for particular finite-difference transport schemes \cite{Coulombel}. A close physical antecedent is the unitary free-fermion front of Eisler and R\'acz \cite{Eisler}, where an Airy-kernel determinant gives particle-number statistics. Our limit instead concerns the complete transmission operator of a finite, locally damped, fixed-pole line. The step beyond a local Airy approximation is \eqref{eq:coeff} for its reversed output corner: its square-integrable tail transfers the local limit to the singular spectrum. This does not establish a new probability law or a new identity for the Airy determinant.

The bound assumes a scalar homogeneous chain with fixed coefficients. It does not apply to chains with varying coefficients, multiple components, active controls or two-way coupling. No constants are uniform in the chosen range. The reservoirs can have soft collective directions even though the drift poles stay fixed: smooth long inputs have small difference norm. Adding amplitude decay $-\gamma I$ to the drift, with $\gamma>0$, multiplies $M_N(t)$ by $e^{-\gamma t}$ and destroys fixed-threshold transmission for any fixed $\gamma$ at linear times. A bounded added loss budget requires $\gamma N=O(1)$. General coupling errors, finite reservoir bandwidth and the cost of implementing global decoding rotations remain separate questions.

Even for the exact stencil, the bulk leading coefficient is open. At fixed $\alpha v_r<1$, multiplying the surviving spatial length by the transmitting frequency width suggests the coefficient
\[
 \frac{1-\alpha v_r}{\pi}
 \left(\frac{C_r\log(1/\eta)}{\alpha}\right)^{1/(2r)}
 \quad\text{multiplying }N^{1-1/(2r)} .
\]
This is a conjecture, not the assertion of Theorem~\ref{th:bulk}. No formula uniform between the bulk and critical window, or rate of convergence uniform in $r$ or $s$, has been proved. The case $r=1$ has quadratic damping from the outset and is not covered by the Airy theorem.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}